\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.16in,textheight=8.91in,centering,headsep=17pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[pdfencoding=auto,bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdftitle={A removal theorem for matrix products over arbitrary fields},pdfauthor={Kevin Cui},
  pdfsubject={A rank removal theorem, vector completion and sparse tensor restrictions},pdflang={en-US},pdfdisplaydoctitle=true}
\DeclareFontShape{OMX}{cmex}{m}{n}{<-> cmex10}{}
\DeclareFontShape{OMS}{cmsy}{m}{n}{<-> cmsy10}{}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}

\newcommand{\spanof}{\operatorname{span}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\srk}{\operatorname{srk}}

\newcommand{\codim}{\operatorname{codim}}
\title[Matrix removal over arbitrary fields]{A removal theorem for matrix products\\ over arbitrary fields}
\author{Kevin Cui}
\thanks{Local research revision. The arguments have not been independently refereed.}
\makeatletter
\renewcommand{\@settitle}{\begingroup\centering
  \fontsize{15}{19}\selectfont\bfseries\@title\par\endgroup}
\renewcommand{\@setauthors}{\begingroup\centering
  \vskip 13pt\relax\normalsize\scshape\authors\par\endgroup}
\makeatother
\date{December 28, 2026}
\begin{document}
\begin{abstract}
Let a bipartite graph have $m$ vertices in each part. Assign to
its edges bilinear forms that are sums of a bounded number of
matrix products. In each product the two factors depend on the
respective endpoints and the inner dimension is $O(m)$. Each
scalar coefficient may depend on the whole edge. If the sum of
the ranks after cancellation is $o(m^3)$, we can delete $o(m^2)$
edges and impose a total of $o(m^2)$ linear conditions at the
vertices so that every remaining form vanishes. The estimate is
uniform over fields. Two samples of vertices suffice for a single
product. For the weighted case we separate levels of the rank of
an affine matrix pencil by polynomials of bounded degree.
Applications include a vector completion lower bound and an
obstruction to diagonal restrictions of direct sums of matrix
multiplication tensors when only one party has a sparse basis.
\end{abstract}
\maketitle
\markboth{Kevin Cui}{Matrix removal over arbitrary fields}

\section{Introduction}

If a bilinear form has small rank, it vanishes after a small
restriction on one of its two spaces. Suppose now that the forms
are indexed by the edges of a bipartite graph. A vertex must use
the same restriction on every incident edge. Can one still make
the total number of linear conditions small?

Arbitrary edge forms need not admit such restrictions. At $(b,c)$ in the
complete bipartite graph take the rank-one form $x_c y_b$ on two
copies of the coordinate space of dimension $m$. Each surviving
edge requires at least one of its two coordinate forms to vanish.
At a given vertex these forms are independent. Even after deleting
$o(m^2)$ edges the total codimension is at least $m^2-o(m^2)$.
A common factorization of the edge matrices changes the answer.

\subsection{The removal theorem}
Write $[m]=\{1,\ldots,m\}$. Let $\mathbb K$ be any field.
Let $E\subseteq[m]\times[m]$. The space at a left vertex $b$ is
$\mathbb K^{u_b}$ and that at a right vertex $c$ is $\mathbb K^{v_c}$.
Fix $d\ge1$ and $C>0$. Consider the matrices
\begin{equation}\label{eq:sum}
    T_{bc}=\sum_{j=1}^d w_{bc,j} A_{b,j}B_{c,j},
    \qquad A_{b,j}\in\mathbb K^{u_b\times r_j},\quad
    B_{c,j}\in\mathbb K^{r_j\times v_c},\quad
    \sum_j r_j\le Cm .
\end{equation}
The scalars $w_{bc,j}$ are arbitrary. We use ordinary bilinear
pairings $x^\top T_{bc}y$. All vector spaces are finite-dimensional,
with no bound on $u_b$ or $v_c$. All asymptotic assertions are
uniform with the displayed constants fixed. In particular, the
field can vary with $m$.

\begin{theorem}[Matrix removal]\label{thm:weighted}
As $m\to\infty$, if $\sum_{(b,c)\in E}\rank T_{bc}=o(m^3)$, there exist
$E_0\subseteq E$ and subspaces $L_b\le\mathbb K^{u_b}$,
$R_c\le\mathbb K^{v_c}$ such that
\[
 |E_0|+\sum_b\codim L_b+\sum_c\codim R_c=o(m^2),
             \qquad
 x^\top T_{bc} y=0
\]
for every $(b,c)\in E\setminus E_0$, $x\in L_b$ and $y\in R_c$.
\end{theorem}

The hypothesis measures rank after the products have been added. Each summand
may be invertible on every edge. Even after extending the coefficients by zero off $E$, the
matrices $(w_{bc,j})_{b,c}$ may have unbounded rank. We impose no bound on
norms, denominators or condition numbers.

Both costs in the conclusion are necessary. On a perfect matching
take $A_b=B_c=I_m$. The rank sum is $m^2$, but without edge deletion
each matched pair requires total codimension at least $m$. Conversely,
on the complete bipartite graph take $A_b=B_c=(1)$. The same rank sum now
requires deletion of all edges if no local conditions are allowed.

\subsection{A completion problem}
For a positive integer $t$, consider matrices $P$ with rows and
columns indexed by $E$, each entry a $t$-by-$t$ block. Prescribe
\begin{equation}\label{eq:fit}
   P_{(b,c'),(b',c)}
        =\ind_{\{(b,c')=(b',c)\}} I_t
              \qquad\text{whenever }(b,c)\in E .
\end{equation}
All other blocks are free. Denote the minimum rank by $r_t(E)$.
The scalar matrix is the case $t=1$.

\begin{theorem}\label{thm:vector}
If $0<\delta\le1$ and $|E|\ge\delta m^2$, then for all sufficiently
large $m$, over every field and for every integer $t\ge1$,
\begin{equation}\label{eq:vector}
  r_t(E)\ \ge\ \frac{\delta^2}{10}\,tm
                     \left\lfloor\frac{\log^*m}{2}\right\rfloor .
\end{equation}
Here $\log^*m$ counts the base-two logarithms needed to reach
a number at most one.
\end{theorem}

The infimum over $t$ permits arbitrarily long vector messages.
The pattern \eqref{eq:fit} arises both from a coordinate readout of
matrix multiplication and from an index coding problem. In the
latter, receiver $b$ wants the messages in its row and knows all
messages in columns absent from that row. Theorem~\ref{thm:vector}
gives a lower bound even if the receiver uses all transmitted
symbols jointly.

\subsection{A restriction at one party}\label{sec:one-intro}
A matrix multiplication tensor with index sets $A,B,C'$ is
\[
             \sum_{a\in A,\,b\in B,\,c\in C'}
                    e_{ab}\otimes e_{ac}\otimes e_{bc}.
\]
Use a direct sum of $J$ such tensors, each index set having size
at most $m$. All three parties see the block index. A restriction
applies one linear map at each party to the entire direct sum.
The first two output spaces have dimension $N$ and the third
has dimension $L$. For $H\in\mathbb K^{L\times N}$ put
\[
           D(H)=\sum_{i=1}^N e_i\otimes e_i\otimes H e_i .
\]
The slice rank $\srk$ is the minimum number of summands, each
a vector in one mode times a matrix in the other two. We allow
the separated mode to vary from summand to summand.

\begin{theorem}\label{thm:one}
Fix $D$ and let $m\to\infty$. Let $T$ be the output of a restriction in which every
row of the third map has at most $D$ nonzero entries in the
tagged coordinate basis. The first two maps, the coefficients
and $H$ are unrestricted. Uniformly in $J,L,N$,
\[
     \srk\big(D(H)-T\big)=o(Jm^2)
                         \quad\Longrightarrow\quad
                         \rank H=o(Jm^2).
\]
\end{theorem}

In particular, for an exact diagonal restriction of size $N$,
if the third map has a row space with a basis of such sparse
vectors, then $N=o(Jm^2)$. Indeed all its rows are independent
by flattening, and a change to that basis replaces the identity
by an invertible $H$. The support bound counts entries across all
blocks, with no column restriction. Contributions from different
blocks may cancel.

\subsection{Context and proof strategy}
For matrix multiplication, retaining coordinates at all three
parties gives the combinatorial problem of zeroing out, studied
for example in \cite{AB}. Allowing linear restrictions leads to
the exact subrank problem \cite{KMZ,V}. Vengrovski reports a separation
at side five \cite{Vfive}. Theorem~\ref{thm:one} places the
support assumption on a single party and permits changes of
output basis there. It gives no vanishing bound for three arbitrary
maps.

The completion interpretation of linear index coding goes back
to the fitting-matrix method \cite{BYBJK}. The analogous
combinatorial obstruction for placement delivery arrays follows
from the hypergraph argument of Shangguan, Zhang and Ge \cite{SZG}.
A related manuscript \cite{CuiCache} gives an information bound
for arbitrary delivery in the corresponding caching model. Its
submodular argument and the proof of the single-product case
below use the same two samples. Here we obtain simultaneous
annihilation of bilinear forms, including sums with edge weights.
We include all the proofs.

Section~\ref{sec:single} gives a finite inequality for the cost
of removing one product. Section~\ref{sec:completion} applies it
to completions. In Section~\ref{sec:weights}, a polynomial that
vanishes with high multiplicity at the low-rank points separates
any specified high-rank point in bounded degree. This argument is
related to symbolic power bounds \cite{ELS}. It lets us replace
the edge weights by a bounded list of products with no scalar
weights, keeping the rank small after cancellation. Sections
\ref{sec:sample} and \ref{sec:one} prove the tensor restriction
theorem. Section~\ref{sec:four} applies it to a fixed four-site
supply of shared indices.

\section{One product and two samples}\label{sec:single}

For $T_{bc}=A_bB_c$ with inner dimension $r$, call the sum of the
local codimensions the \emph{dimension cost}. The \emph{edge cost}
is the number of deleted edges. Both are measured before
normalization. Put $S=\sum_{(b,c)\in E}\rank T_{bc}$.

\begin{theorem}[One product]\label{thm:operator}
Let $0<\eta\le1$ and let $0=k_0<k_1<\cdots<k_L$ be integers with
$t_i=k_{i+1}-k_i$. For a single product, there is a choice of
deletions and local restrictions annihilating every remaining
pairing, with edge cost at most $\eta m^2$ and dimension cost at most
\begin{equation}\label{eq:finite}
     \frac{k_{L-1}}m S+
     \frac{mr}{L}\left(\frac1\eta+
                         \sum_{i=0}^{L-1}\frac{2^{k_i}}{t_i+1}\right).
\end{equation}
No bound is required on $r$ or on the outer dimensions.
\end{theorem}

\begin{proof}
Let $U_c=\operatorname{im} B_c\subseteq\mathbb K^r$ and put
$U(P)=\sum_{c\in P}U_c$. Let $N_b$ be the neighborhood of $b$.
For $S_k$ the set of values of $k$ independent uniform draws from
$[m]$ with replacement, put
\[
   G(k)=\frac1m\sum_b \E \dim U(N_b\cap S_k).
\]
This function is nondecreasing and bounded by $r$. Fix a stage with
$k=k_i$ and $t=t_i$. Draw $S_k$ and partition the left vertices
by the value of $N_b\cap S_k$. For a class $B$ write
$W_B=U(N_b\cap S_k)$, $b\in B$, and let $P_B$ consist of the
columns adjacent to at least $\eta|B|$ vertices of $B$.
Delete the edges from $B$ to columns outside $P_B$. This costs
at most $\eta m|B|$ edges.

Take a fresh sample $T$ of $t$ columns, independently with replacement.
Put
\[
         Z_B=W_B+U(T\cap P_B).
\]
At $b\in B$ impose the condition $x^\top A_b Z_B=0$, meaning that
the covector vanishes on $Z_B$. At $c$ require $B_c y\in Z_B$
for every class $B$ with $c\in P_B$. These conditions give the
desired zero products. They impose no relation between vectors
at different vertices.

On the left, imposing the condition on $W_B$ alone costs at most
$\sum_{c\in N_b\cap S_k}\rank T_{bc}$ at vertex $b$. The expected
sum over $b$ is at most $kS/m$. The additional cost at $b$ is at
most $\dim Z_B-\dim W_B$. To estimate it, order the columns of
$T\cap P_B$ and expand this difference as a sum of dimension
increments. Restricting the order to columns in $N_b$ only
increases the increments that remain. Each increment is retained
for at least $\eta|B|$ vertices in $B$. Hence
\[
 \eta|B|(\dim Z_B-\dim W_B)\le
 \sum_{b\in B}
       \big(\dim U(N_b\cap(S_k\cup T))-\dim W_B\big).
\]
Summing and averaging bounds the expected additional left cost
by $m(G(k+t)-G(k))/\eta$.

On the right, the cost for class $B$ at $c\in P_B$ is
$\dim(U_c+Z_B)-\dim Z_B$. It is bounded by the increment from
adding $U_c$ to $U(T\cap P_B)$. Conditional on the first sample,
let $a_j=\E\dim U(S_j\cap P_B)$ for a fresh sample of size $j$.
The increments of $a_j$ decrease, since conditioning on more
subspaces only decreases the dimension added by a fixed subspace.
Summing the bounds at $c\in P_B$ and averaging gives
$m(a_{t+1}-a_t)\le mr/(t+1)$. Intersecting conditions costs at
most their sum. There are at most $2^k$ classes.

Average the total cost over a uniform stage. The differences
of $G$ telescope, giving \eqref{eq:finite}. Every edge cost was
at most $\eta m^2$, so some realization satisfies both bounds.
\end{proof}

\begin{corollary}\label{cor:single}
For every $C>0$ and $0<\tau\le1$ there is $\xi(C,\tau)>0$
such that $r\le Cm$ and $S\le\xi(C,\tau)m^3$ imply total cost
at most $\tau m^2$ over every field.
\end{corollary}
\begin{proof}
Take $\eta=\tau/3$ and $L\ge3C(1+1/\eta)/\tau$, with $L\ge2$.
Starting at $k_0=0$ take $t_i=L2^{k_i}$ and $k_{i+1}=k_i+t_i$.
The sum inside \eqref{eq:finite} is at most one. Take
$\xi(C,\tau)=\tau/(3k_{L-1})$.
\end{proof}

\section{Completion rank and linear broadcast}\label{sec:completion}

\begin{proof}[Proof of Theorem~\ref{thm:vector}]
Take a factorization $P=AB$ of a completion through dimension $r$.
Group rows of $A$ by the first vertex $b$ of the edge and columns
of $B$ by the second vertex $c$. For $(b,c)\in E$ the resulting
block $A_bB_c$ has precisely one nonzero subblock, an identity of
size $t$ at the two copies of $(b,c)$. Thus $S=t|E|\le tm^2$.

Apply Theorem~\ref{thm:operator} with $\eta=\delta/4$,
$L=\lfloor(\log^*m)/2\rfloor$ and $t_i=L2^{k_i}$. For large $m$,
$k_{L-1}\le\log_2 m$. Indeed, with $u=4L+4$ we have
$k_{i+1}+u\le2^{k_i+u}$, so $\log^*(k_i+u)\le i+\log^*u$,
and $\log^*u=o(\log^*m)$. In particular $k_{L-1}/m\le\delta/4$.

Retain the blocks on undeleted edges and put zero everywhere else.
Direct sums of the local test spaces show that the rank of the
resulting matrix is at most the dimension cost. After permuting
rows and columns it consists of one identity block of size $t$
per remaining edge, with zeros elsewhere. Thus
\[
  \frac{3\delta}{4}tm^2
       \le \frac{\delta}{4}tm^2+\frac{mr}{L}(1+4/\delta).
\]
Solving for $r$ proves \eqref{eq:vector}.
\end{proof}

\subsection{Interpretation as a broadcast problem}
At each edge $(b,c)$ put an arbitrary vector $z_{bc}\in\mathbb K^t$.
Receiver $b$ wants the vectors in its row. Its side information
consists of all vectors in columns $c$ with $(b,c)\notin E$.
A single linear map of all messages broadcasts $r$ scalars to
every receiver.

\begin{proposition}\label{prop:broadcast}
The least possible $r$ for exact recovery is $r_t(E)$, even with
arbitrary decoding functions.
\end{proposition}
\begin{proof}
For a demanded scalar, compare the zero input with an arbitrary
input in the joint kernel of the broadcast map and all side
information at that receiver. The scalar must vanish on this
kernel. It is therefore a linear combination of the broadcast and
the known coordinates. Subtract the known part. The resulting
linear form is a row of a completion of \eqref{eq:fit} in the row
space of the broadcast. Doing this for every scalar gives
$r_t(E)\le r$. Conversely, broadcast the values of a basis of the
row space of a minimum-rank completion. Every receiver can form
its rows and subtract contributions from known columns. This is
the linear fitting-matrix argument of \cite{BYBJK} in the present
block setting.
\end{proof}

\subsection{A coordinate readout of matrix multiplication}
For a single square block of side $m$, require that the third
party read exactly the coordinates indexed by $E$, once each.
An $|E|$-term diagonal can be obtained with arbitrary maps at the
other two parties if and only if $r_1(E)\le m$. Indeed for a label
$(b,c')$ keep just the $b$ part of its first row, and for $(b',c)$
keep just the $c$ part of its second row. In the pairing with a
third-party coordinate every coefficient is either unchanged or set
to zero, and all required diagonal coefficients survive. Dot products
of these shortened rows therefore give \eqref{eq:fit}. Conversely,
a factorization through dimension $m$ supplies these rows directly.
Thus even one coordinate readout forces $|E|=o(m^2)$.

\begin{example}[A signed pairing]\label{ex:pair}
In a single block take $m=3$ and
$E=\{(b,c):0\le b,c\le2,\ b\ne c\}$. Give an edge color
$t(b,c)=3-b-c$, naming the unused digit. Each color occurs on two
opposite edges. In the two unrestricted maps use the rows of
\[
       U=\begin{pmatrix}1&1&1\\1&2&3\\1&3&6\end{pmatrix},
       \qquad
       V=\begin{pmatrix}3&-3&1\\-3&5&-2\\1&-2&1\end{pmatrix}.
\]
For a label $e=(b,c)$ put $U_{t(e)}$ in the first input's $b$ slot
and $V_{t(e)}$ in the second input's $c$ slot, zero elsewhere.
Use coordinate $e$ for the third map. Since $UV^\top=I$,
the resulting completion has entries
$P_{ef}=\ind_{\{t(e)=t(f)\}}$. Two distinct edges with the same
color are reversed, so the corresponding cross pair is outside
$E$. This verifies \eqref{eq:fit} and gives $D(I_6)$ with exact
signed cancellation. For example the pairing of rows zero and one
is $-3+5-2=0$. All these identities remain valid
after reduction modulo any prime.
\end{example}

\section{Coefficients depending on both endpoints}\label{sec:weights}

We prove the following finite form of Theorem~\ref{thm:weighted}.
For fixed $d,C$ and $0<\tau\le1$ there is $\xi>0$ such that the
total cost is at most $\tau m^2$ if the rank sum in \eqref{eq:sum}
is at most $\xi m^3$. The same $\xi$ works in every characteristic.

\begin{example}[Cancellation on every edge]\label{ex:coeff}
Over $\Q$, for $m\ge2$, take $x_b=b$ and $y_c=m+c$ with $1\le b,c\le m$.
Use two products
\[
  A_{b,1}B_{c,1}=(x_b+y_c)I_m,\qquad
  A_{b,2}B_{c,2}=I_m+e_b e_c^\top .
\]
They factor with inner dimensions $2m$ and $m+1$ using
$[x_b I_m\ \ I_m]$ and $[I_m\ \ e_b]$ on the left, and vertically
stacking $I_m,y_c I_m$ and $I_m,e_c^\top$ on the right.
Each product is invertible. Edge weights
$((x_b+y_c)^{-1},-1)$ give just $-e_b e_c^\top$, killed at a cost
of one dimension per left vertex. The first coefficient matrix
has rank $m$ by the Cauchy determinant, or by clearing denominators
in a linear combination of its columns and evaluating at $-y_c$.
Yet one common row sample $z_c=(x_1+y_c)^{-1}$ suffices to express
the same weight line by the polynomial vector
$(z_c,-1-(x_b-x_1)z_c)$. The example shows why a bounded-rank
hypothesis on the original scalar arrays would be restrictive.
\end{example}

\subsection{Separation by polynomials}

In the next three lemmas the field $\mathbb F$ is algebraically
closed. Vanishing to order at least $l$ at $x$ means that the
translated polynomial in $X-x$ has no term of degree less than $l$.

\begin{lemma}[Separation at a point]\label{lem:mult}
Let $P$ have degree at most $D$ in $a\ge1$ variables. Suppose
$P$ vanishes to order at least $l\ge1$ at every point of a set $X$
and $P(y)\ne0$. There is a polynomial of degree at most
$\lfloor aD/l\rfloor$ that vanishes on $X$ and is nonzero at $y$.
\end{lemma}
\begin{proof}
In characteristic $p>0$ take $Q=p^j$ and $h=\lceil aQ/l\rceil$.
Group the monomials according to their exponents modulo $Q$ and
take $Q$th roots of their coefficients to write
\[
       P(Z)^h=\sum_{0\le\alpha_i<Q} Z^\alpha R_\alpha(Z)^Q .
\]
At $x\in X$ the left side has order at least $aQ$, so belongs
to the ideal generated by $(Z_i-x_i)^Q$ for $1\le i\le a$.
Modulo this ideal $R_\alpha(Z)^Q=R_\alpha(x)^Q$ and the monomials
$Z^\alpha$ in the display form a basis. Thus every $R_\alpha$
vanishes on $X$. At least one is nonzero at $y$, and its degree
is at most $\lfloor hD/Q\rfloor=\lfloor aD/l\rfloor$ for all
sufficiently large $j$.

In characteristic zero, if the conclusion fails, evaluation at
$y$ on polynomials of degree at most $\lfloor aD/l\rfloor$ is a
linear combination of evaluations at finitely many points of $X$.
This follows by taking the annihilator of their span in a
finite-dimensional space. The relation on monomials, the prescribed
vanishing orders at these finitely many points, and the equation
$uP(y)=1$ form a finite list of polynomial identities over the
integers.

For completeness, such identities persist in some algebraically
closed field of positive characteristic. The finitely many scalars
generate a finite separable extension of a rational function field
over $\Q$. Write them by the primitive element theorem as polynomials
in a generator, with coefficients rational functions in a
transcendence basis. The identities hold modulo its monic minimal
polynomial. Include the polynomial quotients witnessing these
divisibilities. Reduce at a prime large enough that the finitely
many denominators of all rational functions remain nonzero
polynomials. Keep the transcendence variables indeterminate and
choose a root of the reduced monic polynomial in an algebraic
closure. The reduced identities contradict the positive
characteristic assertion.
\end{proof}

\begin{corollary}[Rank levels of an affine pencil]\label{lem:chart}
Let $M(z)$ have affine entries in $a\ge1$ variables and at most
$Cm$ columns. For any $s\ge0$ and $\epsilon>0$ there is a common
zero set $Y$ of at most $\binom{a+D}{a}$ polynomials of degree
at most $D=\lfloor aC/\epsilon\rfloor$ such that
\[
     \{z:\rank M(z)\le s\}
            \ \subseteq\ Y\ \subseteq\
     \{z:\rank M(z)\le s+\epsilon m\}.
\]
\end{corollary}
\begin{proof}
Use a basis of all polynomials of that degree bound vanishing
on the first set. At a point of rank $q>s+\epsilon m$, a
nonzero minor of order $q$ has degree at most $Cm$. At every
point of rank at most $s$ it vanishes to order at least
$q-\lfloor s\rfloor>\epsilon m$. Indeed, by multilinearity
at least $q-\lfloor s\rfloor$ of its columns must come from
differences from the value there. Lemma~\ref{lem:mult} separates
the chosen point with the stated degree bound.
\end{proof}

\subsection{Linear spans of the fibers}
A bounded description uses a bounded number of polynomial
equalities and inequations of bounded degree and Boolean operations.
Bounds in the following lemma depend only on the number of
variables and the given description bounds.

\begin{lemma}\label{lem:fibers}
Let $Y\subseteq\mathbb F^h\times\mathbb F^d$ have bounded
description. Partition the first space into a bounded number of
pieces. On each piece the span of the fiber
$Y_z=\{w:(z,w)\in Y\}$ has a basis of polynomial vectors of bounded
degree in $z^{1/Q}$, taken componentwise. Here $Q=1$ in
characteristic zero and $Q$ is a bounded power of the characteristic
otherwise. A common $Q$ works for all sets with the given bounds
over the same field.
\end{lemma}
\begin{proof}
We give the finite elimination argument to account for exceptional
parameters. Eliminate one scalar variable from a conjunction of
polynomial equations and inequations, branching on vanishing leading
coefficients. If there is a nonzero equation, take the univariate
greatest common divisor of all equations by the Euclidean algorithm.
Remove all its factors supported on zeros of the product of the
inequations by dividing by its greatest common divisor with a
sufficiently high power of that product (the degree of the divisor
polynomial suffices). An allowed value exists exactly when the
remaining polynomial has positive degree. If all equations vanish
identically, an allowed value exists unless one inequation vanishes
identically. At every step degrees and the number of branches are
bounded in terms of the starting bounds. Clear nonzero denominators
on each branch. Disjunctions, complements and repeated elimination
therefore preserve bounded description.

For each fiber choose its span dimension and the first coordinate
subset on which projection is an isomorphism from that span.
These conditions are expressible using determinants and at most
$d+1$ points of the fiber at a time. The vector in the span projecting
to a specified standard basis vector is unique and can be defined
using a linear combination of at most $d$ fiber points. Eliminate
the auxiliary variables to describe the graph of any scalar
coordinate of this vector. A nonempty branch of the final univariate
test has exactly one allowed root. Its remaining polynomial has only
that root. The absence of equations cannot give a singleton in
an infinite field.

Write the final polynomial as $a_r(T-b)^r$ with $a_r\ne0$.
In characteristic zero its next coefficient gives
$b=-a_{r-1}/(ra_r)$. In characteristic $p$ write $r=qv$ with
$q$ a power of $p$ and $p\nmid v$. Since
$(T-b)^r=(T^q-b^q)^v$ we have
\[
                    b^q=-a_{r-q}/(va_r).
\]
The coefficients are rational functions of $z$ on each branch,
of bounded degree. Taking $q$th roots of their coefficients and
replacing $z$ by $z^{1/q}$ expresses $b$ rationally in $z^{1/q}$.
The largest power $Q$ of $p$ at most the uniform degree bound
for $r$ is divisible by every possible $q$. Express all terms in
$z^{1/Q}$. Choose the first valid branch, and clear the nonzero
denominators of each basis vector by multiplying the entire vector
by their product. This gives the assertion, including the empty
basis for the zero space.
\end{proof}

\subsection{A single rank gap}
For an edge $e=(b,c)$ write
\[
   X_b(w)=[\,w_1A_{b,1}\ \cdots\ w_d A_{b,d}\,],\qquad
   Y_c=[\,B_{c,1}^{\top}\ \cdots\ B_{c,d}^{\top}\,]^\top ,
   \qquad T_e(w)=X_b(w)Y_c .
\]
Let $w_e$ denote the original coefficient vector. The total cost
is subadditive across edge sets, by taking unions of deletions and
intersections of local test spaces.

\begin{lemma}\label{lem:gap}
Work over $\mathbb F$. For fixed $C,d,\gamma>0$ and
$0<\tau\le1$ there is $0<\alpha<\gamma$ with the following
property. Suppose at every edge there is a subspace
$W_e\le\mathbb F^d$ satisfying
\begin{equation}\label{eq:gap}
  w_e\in W_e,\qquad
  \rank T_e(w)\le d\alpha m\quad (w\in W_e),\qquad
  \rank T_e(w)>\gamma m\quad (w\notin W_e).
\end{equation}
Then total cost at most $\tau m^2$ suffices for $T_e(w_e)$.
The choice of $\alpha$ is uniform over algebraically closed fields.
\end{lemma}

\begin{proof}
Let $\epsilon=\gamma/8$. Choose $k$ such that
$C/((k+1)\epsilon)\le\tau/2$. Extend $w_{bc}$ by zero outside
the graph in the lemma. Take $k$ common independent uniform row
samples with replacement and put
\[
 L_c=\begin{pmatrix}
       X_{b_1}(w_{b_1c})\\ \vdots\\ X_{b_k}(w_{b_kc})
     \end{pmatrix},\qquad
 z_c=(w_{b_1c},\ldots,w_{b_kc})\in\mathbb F^{kd}.
\]
For each $c$, the expected rank increment from adjoining the
matrix for a fresh uniform row is at most $Cm/(k+1)$. This is
the decreasing-increments argument for the span of the sampled
row spaces. By Markov's inequality and averaging, fix the samples
so that at most $\tau m^2/2$ edges have increment greater than
$\epsilon m$. Delete them. Also $\rank L_cY_c\le kd\alpha m$
for every $c$.

Partition the columns by $j=\lfloor\rank L_c/(\epsilon m)\rfloor$,
using at most $1+\lfloor C/\epsilon\rfloor$ values.
In a fixed part, for each $b$ consider the matrix $M_b(z,w)$
stacking the $k$ sampled matrices with parameters $z$ and then
$X_b(w)$. Its entries are affine in $(z,w)$. On the remaining
edges of this part
\[
              \rank M_b(z_c,w_e)\le(j+2)\epsilon m .
\]
Use Corollary~\ref{lem:chart} with $s=(j+2)\epsilon m$ and
tolerance $\epsilon$. This gives a set $Y_b$ of uniformly bounded
description containing every $(z_c,w_e)$ in this row and part.
For every $w$ in the fiber over $z_c$ we have
\[
 \rank T_e(w)\le \rank L_cY_c+3\epsilon m
                  \le(kd\alpha+3\epsilon)m.
\]
Indeed the added rows have dimension at most $3\epsilon m$
modulo the row span of $L_c$. Choose $kd\alpha\le\epsilon$.
By \eqref{eq:gap}, the whole fiber lies in $W_e$.

Use Lemma~\ref{lem:fibers} on each row in this part. Number the
pieces separately at each row, padding the lists of basis vectors
by zeros. Group the remaining edges by the column part and the
index of the piece at their row. For each such group, $w_e$
belongs to the span of at most $d$ vectors $p_{b,j'}(z_c^{1/Q})$
lying in $W_e$. Their degrees and the number of groups depend
only on $C,d,\gamma,\tau$. The exponent $Q$ is common to all
rows. For a fixed group and list index $j'$ the matrix
\[
 T_e\big(p_{b,j'}(z_c^{1/Q})\big)
     =\sum_{s,\nu} (p_{b,j',s,\nu}A_{b,s})
                         ((z_c^{1/Q})^\nu B_{c,s})
\]
is a single unweighted product by concatenation and stacking.
Here $\nu$ is a monomial index. The inner dimension is at most
$C'm$ for a uniform $C'$. Its rank is at most $d\alpha m$ at
every edge of the group.

Let $H$ be a common positive upper bound on the total number
of group and list-index pairs. Both $H$ and $C'$ were determined
without $\alpha$. Impose in addition
$d\alpha\le\xi(C',\tau/(2H))$ from Corollary~\ref{cor:single}.
Apply that corollary separately to each of these products.
Their total cost is at most $\tau m^2/2$. All their pairings
vanish on the common restrictions outside the deleted edges.
By linearity the same holds for each $T_e(w_e)$. Including the
initial deletions proves the estimate.
\end{proof}

\subsection{Choosing the rank levels and returning to the field}
\begin{proof}[Proof of Theorem~\ref{thm:weighted}]
First suppose the field is algebraically closed. Starting with
$\gamma_0=1$, choose $\gamma_{j+1}$ as the $\alpha$ supplied by
Lemma~\ref{lem:gap} for $\gamma_j$ and tolerance $\tau/(2d)$,
for $0\le j<d$. Assume the original rank sum is at most
$(\tau\gamma_d/2)m^3$. Delete the edges of rank above
$\gamma_d m$ at cost at most $\tau m^2/2$. Ignore edges of zero
weight vector, which vanish identically.

For each remaining edge set
\[
     V_j(e)=\spanof\{w:\rank T_e(w)\le\gamma_j m\}.
\]
These spaces decrease, have dimension at most $d$, and all
contain the nonzero vector $w_e$. Some consecutive pair
$V_j(e),V_{j+1}(e)$ therefore coincides. Assign the edge to one
such $j$. Outside the common space the rank is larger than
$\gamma_j m$. Inside, it is at most $d\gamma_{j+1}m$, by
taking a basis from the defining set at level $j+1$ and using
subadditivity. Lemma~\ref{lem:gap} applied to each of the $d$
edge sets finishes the algebraically closed case.

Now extend an arbitrary field $\mathbb K$ to its algebraic
closure, using tolerance $\tau/2$. Retain the exceptional edges.
We show how to realize the required local constraints over
$\mathbb K$ at a cost of at most twice the dimension cost over
the closure. Write $F$ for the undeleted edges and $a$ for the
dimension cost over the closure.

If $\mathbb K$ is infinite, every block matrix
$(\lambda_{bc}T_{bc})_{b,c}$ with separate scalars supported
on $F$ has rank at most $a$, by taking direct sums of the local
test spaces. Choose one, $P$, of maximum rank $q$ over $\mathbb K$.
Every other such matrix $M$ vanishes on the product of the left
and right kernels of $P$. Indeed in bases giving $P$ an identity
pivot block and zeros elsewhere, extend that block by one row
and column in $P+tM$. The resulting minor is identically zero,
and its linear coefficient is the additional entry of $M$.
This is the maximum-rank argument related to \cite{FR}.
Project the two kernels of $P$ onto the individual vertex spaces.
Their total local codimension is at most $2q\le2a$ because each
kernel is contained in the direct sum of its projections.
Testing $M$ supported on a single edge shows that these local
spaces suffice.

For finite $\mathbb K$ use right spaces $R=(R_c)_c$ over the
closure. The least possible dimension cost with these right
spaces is
\[
   \Phi(R)=\sum_c\codim R_c+
        \sum_b\dim\Big(\sum_{c:(b,c)\in F}T_{bc}R_c\Big).
\]
The left spaces are the annihilators of the displayed sums.
For two tuples $R,R'$ the dimension formula gives
$\Phi(R+R')+\Phi(R\cap R')\le\Phi(R)+\Phi(R')$.
Indeed images of sums are sums of images, while the image of an
intersection is contained in the intersection of the images.
Consequently there is a greatest minimizing tuple, obtained by
taking sums of minimizers in finite dimension. It is invariant
under the $|\mathbb K|$th power Frobenius, since all input
matrices are defined over $\mathbb K$. The unique reduced row
echelon basis of each of its spaces is fixed entrywise, so is
defined over $\mathbb K$. The corresponding left annihilators
are defined over the same field. This gives cost at most $a$
and finishes the descent.
\end{proof}

\section{Sampling sparse rows in an arbitrary output basis}
\label{sec:sample}

We turn to Theorem~\ref{thm:one}. A slot is a position in
an ordering of the nonzero entries of a row. The corresponding
row of $H$ may be dense, and an error of small slice rank may add
a dense nondiagonal matrix to every row. We use two sampling arguments
to control these two effects separately.

\subsection{Covering an error space}
Let $i=1,\ldots,L$ index rows and $j=1,\ldots,D$ index slots, with
$D$ fixed. In each slot there are disjoint left and right vertex
sets. Use separate copies of the vertices in different slots.
In slot $j$ every row has one edge $(b_j(i),c_j(i))$, with distinct
edges for distinct rows in that slot. Sample vertices and call a
row \emph{covered} if at least one endpoint of its edge is sampled
in every slot.

\begin{lemma}\label{lem:cover}
Give row $i$ a vector $w_i$ from a common vector space over any
field. Let the dimension of their span be $r$. With independent
vertex sampling of probability $2p$, where $0<p\le1/4$, the
expected number of $w_i$ outside the span of the covered vectors
is at most
\[
                        D r\,p^{-2D-2}.
\]
In particular, if $r=o(L)$, sampling at a sufficiently slowly
vanishing rate leaves only $o(L)$ vectors outside in expectation.
\end{lemma}
\begin{proof}
First take a separate rate $q_j$ uniform on $[p,2p]$ for each slot.
Conditional on all rates sample all vertices independently at their
slot rates. Write $W(S)$ for the span of the vectors of the rows
covered by the sample $S$. Say that a row has a pivotal pair in
slot $j$ if its vector lies outside $W(S)$ but belongs to both
$W(S\cup\{b_j(i)\})$ and $W(S\cup\{c_j(i)\})$.

Condition on the rates and all vertices other than the $2D$
endpoints of a given row $i$. If any configuration of those endpoints
leaves $w_i$ outside, choose an inclusion-maximal such configuration.
It cannot cover the row. A slot with neither endpoint included is
therefore a pivotal pair by maximality. The chosen configuration has
conditional probability at least $p^{2D}$. Thus the probability of
being outside is at most $p^{-2D}$ times the sum of the probabilities
of having a pivotal pair, summed over slots.

Fix a slot and condition on the other slots. With $R$ the sample
in this slot, $f(R)=\dim W(S)$ is the dimension of a sum of vertex
subspaces. Indeed only rows covered in every other slot are eligible,
and each vertex contributes the span of its eligible incident
vectors. In particular $f$ is increasing and submodular. Put
$F(q)=\mathbb E_q f(R)$ under independent sampling at rate $q$ in
this slot. Differentiating the multilinear expectation twice gives
\[
 -F''(q)=\sum_{u\ne v}\mathbb E_q\big[
 f(R'+u)+f(R'+v)-f(R')-f(R'+u+v)\big],
 \qquad R'=R\setminus\{u,v\},
\]
where addition means adjoining a vertex. Each bracket is the
dimension of the intersection of the two enlarged spaces modulo
the old space. All brackets are nonnegative. At a pivotal pair
neither endpoint was sampled and the bracket is at least one,
witnessed by the class of $w_i$. Edges are distinct within this slot,
so the expected number of its pivotal pairs is at most $-F''(q)$.

Now $0\le F\le r$, $F'\ge0$ and $F''\le0$. Averaging over the rate
bounds the number of pivotal pairs in expectation by
\[
             \frac{F'(p)-F'(2p)}p\le\frac{r}{p^2}.
\]
Combine the bounds and increase every rate to $2p$ by coupling.
Increasing the sample cannot increase the number of outside
vectors.
\end{proof}

We state the next step in terms of two-tensors, which we also
call matrices. A quotient on one side is the linear map induced
by quotienting its vector space. Its cost is the dimension lost.

\begin{lemma}\label{lem:diagonal}
Use the distinct-edge hypothesis in each slot above. Work over any
field with $m\to\infty$. Let $T_i$ be matrices
on two copies of a coordinate space of dimension $O(L)$, each a
sum of $D$ components.
The component in slot $j$ is in
$U_{b_j(i)}\otimes V_{c_j(i)}$ for vertex subspaces of total
dimension $O(L)$ summed over all vertices. Suppose after initial
quotients of total cost $o(L)$ the matrices $T_i$ are images of
diagonal matrices up to errors spanning a space of dimension $o(L)$.
No support restriction is imposed on the diagonals.

There are further quotients of total cost $o(L)$ and at most $o(L)$
exceptional rows such that the sum of the ranks of the remaining
images of $T_i$ is $o(Lm)$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:cover} to the error matrices as vectors. Quotient
by all sampled vertex subspaces, using their images in the current
spaces. Fix a sample with dimension cost and outside count both
$o(L)$ by averaging. Every covered $T_i$ vanishes. Discard the
outside rows. For every remaining row its error is a combination
of the covered errors. Subtracting that combination of the covered
rows shows that $T_i$ is now the image of some diagonal matrix
$D_i$. Fix such lifts.

Let $s=\lceil\sqrt m\rceil$. We show that only $o(L)$ coordinate
positions occur in at least $s$ of the supports of these $D_i$.
Independently sample vertices again, this time with any fixed
probability $q>0$. For each such position, the probability of
covering at least one of its rows tends to one uniformly. In fact
one can choose a diverging number of disjoint sets of endpoints,
each set covering some row from its list. After choosing $h$ sets
of $D$ vertices each, a row can fail to have a cover avoiding them
only if both ends of some edge already lie in the used set.
By injectivity in each slot there are at most $D(hD)^2$ such rows.
Thus the construction works for any fixed number of steps as
$m\to\infty$. Each disjoint cover is sampled with probability $q^D$.

Quotient provisionally by this second sample. The union of the
supports of the diagonals of all newly covered rows has size at
most twice the cumulative quotient cost. Indeed all their images
vanish. Combine them with independent uniform coefficients from
$\{0,1\}$. At every position in the union, conditioning on all
coefficients but one with nonzero diagonal entry shows that the
chance of a nonzero result is at least $1/2$, over any field.
Some combination thus has rank at least half the union size.
A quotient decreases matrix rank by at most its cost. Taking expectations, the number of positions of
multiplicity at least $s$ is at most
$(o(L)+O(qL))/(1-o(1))$. Let $q$ tend to zero. The provisional
quotient is no longer needed. Instead kill just these $o(L)$
coordinate vectors on one side. Since the original coordinate space
has dimension $O(L)$, the remaining total rank
is $O(sL)=o(mL)$.
\end{proof}

\subsection{Separating components on different vertex partitions}
\label{sec:separate}
We now have a small sum of ranks for entire rows. We need a similar
bound on the individual components after grouping slots that use
the same vertex partitions. In the following statement there are
$L\ge c_0m^2$ labels with $c_0>0$ fixed.

For each label $i$ there are $s$ left vertices $u_\alpha(i)$ and
$t$ right vertices $v_\beta(i)$, one in each of fixed disjoint parts,
with $s,t$ bounded. Any vertex occurs at most $m$ times, and two
specified vertices on the same side in different parts occur together
in $o(m)$ labels, uniformly. There are $O(L/m)$ vertices on each
side. Associate subspaces $U_u,V_v$ of dimension $O(m)$ to the left
and right vertices, in their respective ambient spaces. We have a
fixed set of pairs of parts $\mathcal H$, and components
\[
 T_i^{\alpha\beta}\in U_{u_\alpha(i)}\otimes V_{v_\beta(i)}
                \quad ((\alpha,\beta)\in\mathcal H).
\]

\begin{lemma}\label{lem:separate}
If $\sum_i\rank(\sum_{\mathcal H} T_i^{\alpha\beta})=o(Lm)$, then on
a subsequence one can quotient the two ambient spaces at total
cost $o(L)$ so that
\begin{equation}\label{eq:avgrank}
               \sum_{i,(\alpha,\beta)\in\mathcal H}
                          \rank \overline T_i^{\alpha\beta}=o(Lm).
\end{equation}
Bars denote images in the quotient.
\end{lemma}

\begin{proof}
For a set $S$ of left vertices put $U(S)=\sum_{w\in S}U_w$ and
$\Delta_u(S)=\dim(U_u+U(S))-\dim U(S)$. This marginal dimension is
nonincreasing in $S$. For an independent sample $S$ of left vertices
of density $p$ put
\[
     d_u(p)=\E\Delta_u(S\setminus\{u\}),\qquad
     H(p)=L^{-1}\sum_u d_u(p).
\]
Make separate definitions for the right side. Both functions $H(p)$
are nonincreasing and uniformly bounded. Pass to a subsequence on
which they converge for all positive rational $p\le1$.

Quotient by the sampled subspaces on each side at expected cost
$O(pL)$. To isolate one component of label $i$, further quotient
by the other vertices of that label on both sides. This kills
all the other components. We estimate the dimension lost on the
two local spaces in this extra test. On the left let $F_i$ be the
set of the label's left vertices. For $u\in F_i$ the loss is at most
\[
      g_{i,u}=\Delta_u(S\setminus\{u\})-
        \Delta_u((S\cup F_i)\setminus\{u\}),
\]
also when $u$ was sampled and the actual loss is zero.

Fix $u$ and condition on $S$. The numbers $g_{i,u}$ are at most
$C_1m$ for a constant $C_1$. For fixed $\tau>0$, if at least
$\tau m$ labels through $u$ have $g_{i,u}>\tau m$, a fresh sample
$S'$ of density $p$ contains some corresponding $F_i\setminus\{u\}$
with probability $1-o(1)$ uniformly for fixed $p>0$. In fact each
other vertex occurs in $o(m)$ of these sets. Greedily choosing
disjoint sets gives a number tending to infinity, and each has
inclusion probability at least $p^s$. On success the additional
dimension drop for $u$ upon adjoining $S'\setminus\{u\}$ is at least
$\tau m$. The probability over $S$ of this many large losses is
therefore at most
\[
                    \frac{d_u(p)-d_u(2p)}{(1-o(1))\tau m}
              \qquad(0<p<1/2),
\]
since the union density is at most $2p$. Otherwise the sum over
labels through $u$ is at most $(1+C_1)\tau m^2$. Thus
\[
      \frac1{Lm}\sum_{i,u\in F_i}\E g_{i,u}
           \le O(\tau)+O\big((H(p)-H(2p))/\tau\big)
\]
for sufficiently large $m$. The same holds on the right. Take a
limsup in $m$, then let rational $p$ decrease to zero and finally
let $\tau$ tend to zero. The bounds vanish since the limiting
monotone functions have right limits at zero.

The rank of each component after the first quotient is bounded
by the original rank of the whole row sum plus the two extra losses,
by the isolation test. Sum over the fixed list of components.
Choosing $p\to0$ sufficiently slowly and averaging the normalized
rank sum and the normalized quotient cost proves \eqref{eq:avgrank}.
\end{proof}

\section{One sparse basis and two unrestricted parties}\label{sec:one}

Recall the tagged direct sum and $D(H)$ of Subsection~\ref{sec:one-intro}.
We first locate a collection of distinct edges in each slot. The
partitions of the rows by their two endpoints determine which
terms must be analyzed together.

\begin{proof}[Proof of Theorem~\ref{thm:one}]
The slice rank of $D(H)$ equals $\rank H$. The upper bound uses
third-mode slices, and a nonsingular minor gives an ordinary
diagonal of that size by restriction and a third-mode basis change.
For the diagonal lower bound, if $r_j$ slices are separated in
mode $j$, contract the third mode by a vector annihilating its
$r_3$ factors and nonzero on at least $N-r_3$ positions. Row
reduction supplies such a vector for a diagonal of size $N$.
The resulting matrix has rank at most $r_1+r_2$ and at least
$N-r_3$.

Suppose the conclusion fails. Restrict the third output to
independent rows of $H$ and the first two outputs to corresponding
minor columns. Thus $L=N\asymp Jm^2$ on a subsequence, using the
input dimension bound $\srk(T)\le Jm^2$. Subsequent selections of
third rows preserve their independence in $H$.
Take a positive fraction of the third output rows with a common
number of nonzero entries. A positive fraction of zero rows
would give a target of slice rank $\Omega(N)$ supported on those
rows, contradicting the error bound. Leave the other two spaces unchanged.
Each slot gives an edge-valued function $(b(i),c(i))$ of the label,
including its tag. For each in turn, if the image has size
$\Omega(N)$ on a subsequence, keep one representative per image
value. Otherwise disregard that slot at cost $o(N)$ third-mode
slices since its columns number $o(N)$. Each remaining slot now
gives an injective edge map. If no slots remain the diagonal slice
rank is already a contradiction.

Every vertex map has fibers of size at most $m$ and at most $Jm$
values. By thinning to a positive fraction one may assume that
two vertex maps on the same side have identical fiber partitions
or every joint fiber has size $o(m)$. To verify this for two maps
write $n_{uv}$ for joint fiber sizes. If $\sum_u\max_v n_{uv}=o(N)$,
drop $u$ fibers with maximum exceeding $\xi m$ for a sufficiently
slowly decreasing $\xi\to0$. The cost is $o(N)$ labels.
Otherwise keep a largest joint fiber for each $u$ on a subsequence
where their total has size $\Omega(N)$. Write $n_u$ for these counts.
Now $v$ is determined by $u$. Keeping a largest $u$ per $v$ retains
at least $\sum_u n_u^2/m\ge(\sum_u n_u)^2/(Jm^2)=\Omega(N)$ labels,
so the partitions agree. Repeat for the bounded list of pairs.

\smallskip\noindent\emph{Localizing the output matrices.}
Write $A_b,B_c$ for the first two maps organized as matrices
of sizes (output)-by-$m$ and $m$-by-(output) at tagged vertices
$b,c$, padding shorter axes by zeros. The actual output at a
retained third row $i$ is
\[
                    T_i=\sum_p w_p(i) A_{b_p(i)} B_{c_p(i)},
\]
with arbitrary coefficients $w_p(i)$. The corresponding target
matrix is diagonal with entries the row of $H$. Quotient by the
separated vectors of the error slices in the first and second
modes respectively. This costs $o(N)$ dimensions and the remaining
errors span a space of matrices of dimension $o(N)$ because they
come only from third-mode slices.

In each slot take the column spaces of $A_b$ and row spaces of
$B_c$ as the vertex spaces. Their dimensions sum to $O(Jm^2)=O(N)$.
Lemma~\ref{lem:diagonal} applies since the retained row count is
$\Omega(N)$. After additional quotients of cost $o(N)$ and
discarding $o(N)$ rows, the sum of the ranks of the actual $T_i$
is $o(Nm)$. All vertex partitions retain their previous properties.

Now take one left part for each distinct partition of the $b$ maps
and one right part for each distinct partition of the $c$ maps.
Its vertices are the cells of the partition, named by values of
a representative map. For each pair of parts actually used by a
slot, collect all such slots into a single component of the sum
for $T_i$. For a left cell take the span of the images of the
column spaces of the corresponding $A_b$ over its slots, and
analogously take row spaces of $B_c$ at right cells. All these
subspaces have dimension $O(m)$. Lemma~\ref{lem:separate} gives
further quotients of cost $o(N)$ after which the rank sum in
each component is $o(Nm)$.

\smallskip\noindent\emph{Applying removal in each block.}
Consider one component and fix a representative slot in it. For
each tag of this slot draw a bipartite graph with edge $(b,c)$ for
each represented label. These edges are distinct. Other slots of
the same component have their left vertices determined by $b$ alone
and their right vertices by $c$ alone. Even their tags agree at
the endpoints of every represented edge, though the tag need not
be that of the representative. On this graph the component matrices
take the form \eqref{eq:sum} with at most $D$ products of inner
dimension $m$. Indeed each tagged vertex determines the required
matrix at its own side, with the common inner index in a slot
padded to $m$. Each edge determines its label and hence its arbitrary
slot coefficients.

The sum of ranks over these $J$ graphs is $o(Jm^3)$.
The finite form of Theorem~\ref{thm:weighted} gives a fixed rank-sum
threshold as a fraction of $m^3$ for each fixed cost tolerance as
a fraction of $m^2$. The proportion of graphs above the threshold
tends to zero. Delete all edges there and apply the theorem to
the other graphs. Letting the tolerance tend to zero gives a total
cost of $o(Jm^2)$ in deleted edges and local codimensions.

Each deleted edge costs at most one third-mode slice, using its
unique label. Each local codimension costs at most one slice in
the corresponding output mode. In detail, at a left vertex the
allowed row coefficient space has an annihilator of dimension
the local codimension. At a right vertex the same holds on the
column side. Vanishing on their product means that every remaining
edge matrix is the sum of a matrix with columns in the first
annihilator and a matrix with rows in the second. Expand in the
fixed bases of these two spaces and collect coefficients over all
incident edges. This gives the asserted slice counts.

Consequently the full output has slice rank $o(N)$ after the
quotients. The remaining error does as well. Before quotienting,
the retained rows of $H$ still have rank $\Omega(N)$, so their
target has slice rank $\Omega(N)$. A quotient of cost $k$ decreases
slice rank by at most $k$, as is seen by choosing a linear section
and expanding the kernel part into slices. This is a contradiction.
\end{proof}

\section{A four-site application}\label{sec:four}
We give an example in which the preceding obstruction survives
grouping two sites and allowing a small rank correction. This also
specifies the scale of the comparison.

On sites $0,1,2,3$ let each letter on $ij$ supply the shared index
$\sum_{a=1}^8 e_a^{(i)}\otimes e_a^{(j)}$, with one-dimensional
factors elsewhere. Use eight letters each on $01,23$ and two on
each remaining pair. Take their direct sum with the letter visible
at every site, as in the shared-label model of \cite{Cui}. The supply
is fixed before taking its $n$th tensor power. A word includes all
copy indices. Its load on a cut is the number of letters crossing
that cut. Write $K_n$ for the sum over words of $8$ raised to their
least load over the seven cuts. Write $N_n$ for the largest exact
diagonal size under four linear maps over a field $\mathbb K$ on
the entire power. The notation $N_n$ leaves the field implicit.
The case $\mathbb K=\Q$ is of particular interest here.
The individual word bounds give $N_n\le K_n$ by the partition
rank of a diagonal \cite{Naslund}, even though the maps may mix
words.

For each word put
\[
 l=\min(h_0,h_1,h_2,h_3,h_*),\qquad
 E(w)=\tfrac12\sum_{i=0}^3(h_i-l)+h_*-l ,
\]
where $h_i$ is the singleton load and $h_*$ the load at $01\mid23$.
These are the five cuts compatible with the grouping we use.

\begin{lemma}\label{lem:window}
For the fixed supply above,
\[
      K_n\sim \sum_w8^l=\Theta(64^n/n^2),\qquad
      \sum_{w:E(w)\ge R_n}8^l=o(K_n)\quad(R_n\to\infty).
\]
\end{lemma}
\begin{proof}
Sample the six pair types with probabilities $1/4$ each on
$01,23$ and $1/8$ elsewhere. Including their multiplicities,
$\sum_w8^l/64^n=\E\,2^{-E(w)}$ since $n+h_*-3l=E(w)$.
The two omitted cuts have mean $3n/4$ and the five retained ones
mean $n/2$. By the exponential moment bound on their bounded
independent load differences, using all seven cuts changes this
expectation by an exponentially small amount.

For completeness, $Y=(h_i-h_*)_{i=0}^3$ is a centered walk on
$\Z^4$ with steps $(1,1,0,0),(0,0,1,1)$ and the four vectors
with one $-1$ in each sibling pair and zeros elsewhere. Step
differences span $\R^4$. Fourier inversion on the lattice of step
differences gives $\sup_y\Pr(Y=y)=O(n^{-2})$. Indeed, on a dual
fundamental cell the step characteristic function has modulus
strictly below one away from the origin and a negative definite
quadratic term at zero. Integrating the Gaussian bound gives the
claim. On each fixed bounded set of admissible lattice points the
rescaling by $\sqrt n$ gives a positive Gaussian limit for
$n^2\Pr(Y=y)$, since the common translation phase cancels.
There is a bounded representative for every coset since the
lattice has finite index. Each $y$ determines the five offsets
$h_i-l,h_*-l$ uniquely by their minimum zero. Their weights
$2^{-E(w)}$ are summable over all nonnegative offsets, so the
uniform estimate, the bounded representatives and a tail sum
give both assertions.
\end{proof}

\subsection{Passing to three parties}
A station matrix has output labels as rows and tagged input
coordinates as columns. In a word, a coordinate at a site is a
choice of the indices on its incident letters.

\begin{corollary}\label{cor:four}
Let $P$ be the map at just one site of a diagonal extraction over $\mathbb K$
of size $N$. For any matrix $H$ with $N$ columns, suppose $HP$ is
the sum of a matrix with at most $D$ nonzeros per row for fixed $D$
and a matrix of rank $o(K_n)$. Then $\rank H=o(K_n)$. There are no
restrictions on the other three maps or on the entries of $H$.
The same holds if the output differs from the claimed diagonal by
$o(K_n)$ products separated individually at the four singleton cuts
or at $01\mid23$.
\end{corollary}
\begin{proof}
By symmetry take the distinguished site to be $0$.
If $\rank H=\Omega(K_n)$ on a subsequence, apply
$\lceil cK_n\rceil$ independent rows of $H$ at site $0$ for a
sufficiently small fixed $c>0$. Replacing this new map by its sparse
part costs $o(K_n)$ singleton terms. On a positive fraction of its
rows keep a fixed row length. For each slot either some fixed bound
on $E$ retains a positive fraction along a subsequence, or the
fraction below every fixed bound vanishes. In the latter case
discard a vanishing fraction below a slowly growing threshold.
After the finitely many decisions every used word has $E\le R$
or $E\ge R_n$ for a fixed $R$ and $R_n\to\infty$. Choose columns
of the retained rows of $H$ giving a nonsingular $L$-by-$L$ minor
$H'$ with $L=\Omega(K_n)$. Restrict the other three outputs to
these column indices. The target becomes
$\sum_{i=1}^L H'e_i\otimes e_i\otimes e_i\otimes e_i$.

Expand the words with $E\ge R_n$ at a cheapest of the five cuts as
a total of $o(K_n)$ separated terms by Lemma~\ref{lem:window}. To group $2,3$ into one party,
first annihilate terms at $2$ or $3$ by quotienting those two sites
by their respective separated vectors. If the cost is $p_2+p_3$,
the images of $e_i\otimes e_i$ lose at most $p_2+p_3$ dimensions.
Indeed the diagonal values of products of the two dual spaces span
a space of at most that codimension. In the first space choose a
vector nonzero on all but at most $p_2$ coordinates by row reduction
and multiply the second space by it. Retain an independent subfamily
of the images, keeping its labels at $1$, and map those images to
basis vectors at the grouped party. The remaining columns of $H'$
are independent, so the new target is a permutation of $D(H'')$
with $\rank H''\ge L-p_2-p_3$. Terms at $0,1,*$ are now ordinary
slices. All these errors total $o(K_n)$ slices.

For $E\le R$ the five loads are $n/2+O_R(1)$ since the singleton
loads sum to $2n$. Each grouped word is a matrix product whose
three axes have sizes $2^{3n/4+O_R(1)}$, with the internal $23$
factor absorbed in the grouped map. Take a common upper bound
$m=\lceil C_R2^{3n/4}\rceil$. For the $J$ words in this window
$Jm^2=O_R(K_n)$ by their tree costs, and $Jm^2=\Omega(K_n)$
by the surviving target slice rank. The distinguished party still
uses at most $D$ slots per row. This contradicts
Theorem~\ref{thm:one}.
\end{proof}

\subsection{Rigidity on a bounded window of input columns}
For a station matrix $P$ let $P^{[R]}$ denote its columns with the
offset $E(w)\le R$ used in the proof above.

\begin{corollary}\label{cor:rigid}
Fix $c>0$ and $D\ge1$. There are constants $R,\eta>0$ such that
for every sufficiently large $n$, at each individual station of
any exact witness, one has
\begin{equation}\label{eq:rigid}
       \rank(HP^{[R]}-S)\ \ge\ \eta K_n .
\end{equation}
Here $H$ is \emph{any} matrix of rank at least $cK_n$ and $S$ has
at most $D$ nonzeros per row. The same $R,\eta$ work for all
witnesses and row counts. The number of columns of $P^{[R]}$
is $O_R(K_n)$.
\end{corollary}
\begin{proof}
Otherwise take a sequence with $R_n\to\infty$ and rank difference
$o(K_n)$. Delete the words with $E(w)>R_n$, paying $o(K_n)$
separated terms at the five cuts by Lemma~\ref{lem:window}. Extend the
remaining station map by zero on the deleted columns. Its product
on the left by $H$ is row sparse up to rank $o(K_n)$, contradicting
Corollary~\ref{cor:four}. Finally $h_i-l\le2R$ in the fixed window,
so its column count is at most $8^{2R}\sum_w8^l=O_R(K_n)$.
\end{proof}

In particular take $H$ to select any $\lceil cK_n\rceil$ output
rows. The bound then concerns a matrix with both dimensions of
order $K_n$ whenever this many outputs exist. It also excludes
approximations with at most $C K_n$ nonzero entries in total for
any fixed $C$. In fact take $\lceil cK_n\rceil$ independent rows
of $H$ and retain half of them with bounded support in $S$, using
the corollary with adjusted constants. The window can depend on
the constants. With all columns included, the same proof excludes
any subspace of dimension $\Omega(K_n)$ in the row space of $P$
that has a bounded-support basis, even after a rank-$o(K_n)$
perturbation. For an exact extraction the rows of $P$ are
independent by flattening.

\begin{corollary}\label{cor:circuit}
Suppose exact witnesses have size $\Omega(K_n)$. For every fixed
depth, a linear circuit computing the map at any one station
requires $\omega(K_n)$ wires. The same conclusion holds for
computing that map up to a correction of rank $o(K_n)$.
\end{corollary}
\begin{proof}
A gate forms an arbitrary linear combination of its incoming
values. Count wires, allow shared gates and unbounded fan-in, and
count depth along input--output paths. Choose $\lceil cK_n\rceil$
outputs for some fixed $c>0$. Suppose the circuit uses at most
$C K_n$ wires on a subsequence.

Trace each chosen output backwards, one level at a time, retaining
a positive fraction of the outputs at each of finitely many steps.
At each level the current list has bounded length per output.
For each position in the list retain a positive fraction with the
same type (input, empty or gate). At a gate either a fixed fan-in
bound holds on a positive fraction along a subsequence, or one can
retain a positive fraction where the minimum fan-in tends to
infinity. This is the same bounded-or-diverging selection used for
the offsets. In the former case expand the gate into a bounded list
of terms with their coefficients. In the latter case stop tracing
this position. There are only $o(K_n)$ possible gates there in
total, by the wire count. Their values therefore contribute a
matrix of rank $o(K_n)$ on the retained outputs.

After the fixed number of levels the expanded terms give bounded
row support and the stopped terms have total rank $o(K_n)$.
Restriction to the retained labels contradicts
Corollary~\ref{cor:four} with a row selector. Any extra rank correction is absorbed in
the same estimate.
\end{proof}

This conditional conclusion does not prove rigidity for a specified
explicit matrix or rule out linear size at growing depth. The
order of $N_n$ for unrestricted maps remains open, including
over the rational numbers.

\subsection{Dictionaries and basis changes}
Corollary~\ref{cor:rigid} still holds if each row of $S$ uses at most $D$
products of covectors from fixed lists on the two input axes,
with at most $D$ times the dimension of each axis many covectors
per list. The lists can be dependent, are chosen separately for
each word, and are shared by all rows on that word. Indeed the
tail argument uses only the number of tagged terms per row.
In the remaining grouped words give each listed covector its own
coordinate, absorbing the corresponding contraction into the
opposite unrestricted map on that axis. The new axes have size at
most $Dm$ and the distinguished map is now row sparse in the
ordinary basis. This covers arbitrary separate changes of basis on
the two axes. A general change of basis on their tensor product
need not have this form.

\section*{Use of AI}
OpenAI's ChatGPT (Codex) was used throughout this local research
revision, including development and checking of the derivations,
the two-sample argument, the polynomial separation and descent
proofs, the tensor applications, literature searches, finite
examples and typesetting. The finite checks do not constitute
formal verification or independent review.

\end{document}